\pdfoutput=1
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.09in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage{tcolorbox}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newtcolorbox{headline}{colback=blue!3!white,colframe=blue!55!black,
  boxrule=0.9pt,arc=2pt,left=7pt,right=7pt,top=3pt,bottom=5pt}
\newcommand{\Sch}{\mathfrak S}
\newcommand{\QSch}{\widetilde{\mathfrak S}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Fl}{\operatorname{Fl}}
\newcommand{\ini}{\operatorname{in}}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\M}{\overline{\mathcal M}}
\title{Positive formulas for mixed quantum Schubert products\\
and equivariant Gromov--Witten invariants\\
of partial flag varieties}
\renewcommand{\shorttitle}{Quantum Schubert products on partial flag varieties}
\author{Matthew J. Samuel}
\begin{document}
\begin{abstract}
We give positive formulas for mixed products of quantum double
Schubert polynomials, degree by degree. When the two parameter
alphabets agree, the coefficients are genus-zero, three-point
equivariant Gromov--Witten invariants. The Peterson--Woodward
comparison extends both formulas from complete to partial flags
in type~A. In the mixed case each summand is a product of distinct
differences $y_i-z_j$; in the equivariant case it is a product of
distinct roots $y_i-y_j$ with $i>j$. The multiplicities count
standard monomials. Both rules use minors of a polynomial matrix
$C(s)$ and of the product $MC(1)$. The quantum degree bounds the
column degrees of $C(s)$, and the free entries of $M$ index the factors.
\end{abstract}
\maketitle

\section{The two positive rules}

Write $\QSch_w$ for the quantum double Schubert polynomial of
Kirillov and Maeno \cite{kirillov2000quantum}, negating their second
alphabet so that $\QSch_{21}(x;y)=x_1-y_1$. We work in the stable polynomial ring:
the $\QSch_t(x;y)$, $t\in S_\infty$, form a basis over
$\mathbb Z[q,y,z]$ of $\mathbb Z[q,x,y,z]$ by linear quantization
\cite[\S 3]{lam2014quantum}. We use the product convention
\begin{equation}\label{eq:product}
 \QSch_a(x;y)\QSch_b(x;z)
 =\sum_{t,d} q^d c_{a,b}^{t,d}(y;z)\,\QSch_t(x;y),
 \qquad q^d=\prod_i q_i^{d_i}.
\end{equation}
Here $d$ runs over finitely supported nonnegative degrees.
Fix a term, taking $n\ge2$ large enough that $a,b,t\in S_n$ and
$d_i=0$ for $i\ge n$. Put $|d|=\sum_i d_i$. The degrees of $x_i,y_i,z_i$
are one and that of $q_i$ is two.

\begin{headline}
\begin{theorem}[Positive mixed and equivariant quantum products]\label{th:main}
Let $a,b,t\in S_n$, $d\in\mathbb Z_{\ge0}^{n-1}$ and
$k=\ell(a)+\ell(b)-\ell(t)-2|d|$. Then
\begin{align*}
 c_{a,b}^{t,d}(y;z)
 &=\sum_{\substack{S\subseteq[n]\times[n-1]\\ |S|=k}}
    N_S^{\mathrm{mix}}\prod_{(i,j)\in S}(y_i-z_j),\\
 c_{a,b}^{t,d}(y;y)
 &=\sum_{\substack{S\subseteq\{(i,j):\,1\le j<i\le n\}\\ |S|=k}}
    N_S^{\mathrm{eq}}\prod_{(i,j)\in S}(y_i-y_j).
\end{align*}
The $N_S$ are finite nonnegative integers given by
Construction~\ref{con:rule}. Each summand uses each node at most once.
\end{theorem}
\end{headline}

The sums are empty for $k<0$. For $k=0$ the only multiplicity is
the ordinary three-point Gromov--Witten invariant in degree $d$.
For $d=0$ we recover the two coefficients of \cite{splitDoubleRule}
by a different construction, without doubling the rank.

Mihalcea proved equivariant quantum positivity in the simple
differences $y_{i+1}-y_i$ \cite{mihalcea2006positivity}. Xiao and Yue
proved mixed positivity in the appendix to \cite{samuelquantum}.
The point here is to give the multiplicities for all triples and
all degrees, with distinct factors in each product. Specializing
$z=y$ in a mixed summand can give a negative root. We compute the
second sum independently.

The rule uses two matrices. Build $C(s)$ from $a,t,d$, then use $b$
to impose rank conditions on $MC(1)$. Only $M$ changes between the
mixed and equivariant rules.

Write $[n]=\{1,\ldots,n\}$, $A_p=\{a(1),\ldots,a(p)\}$ and
$T_p=\{t(1),\ldots,t(p)\}$, with $A_0=\varnothing$.
Compare sets of the same size by sorting
each increasingly and comparing componentwise.

\begin{construction}[The multiplicities]\label{con:rule}
Assume $k\ge0$. Throughout, $1\le p<n$ and $B$ runs over the
$p$-subsets of $[n]$.
\begin{enumerate}
\item \emph{Polynomials.} Give $P_B(s)$ independent coefficients in
powers $s^0,\ldots,s^{d_p}$, except that
\[
 P_{A_p}(0)=1,\qquad P_B(0)=0\ \text{if }B\ngeq A_p,\qquad
 [s^{d_p}]P_B=0\ \text{if }B\nleq T_p.
\]
Denote the free coefficients by $f$. If $d_p=0$ and $A_p\nleq T_p$,
the constant term of $P_{A_p}$ is assigned both $1$ and $0$;
set all $N_S=0$ and stop.
\item \emph{Frame.} In column $p$ of the $n\times(n-1)$ matrix $C(s)$,
put zeros in rows $A_{p-1}$ and $P_{A_{p-1}\cup\{i\}}(s)$ in each
remaining row $i$.
\item \emph{Frame minors.} Let $D_B(s)$ be the minor of the first
$p$ columns of $C(s)$ on rows $B$, taken \emph{in the order they
occur in $a$}. Put $D_\varnothing=1$. Impose
\begin{equation}\label{eq:frame}
 D_B(s)=P_B(s)D_{A_{p-1}}(s).
\end{equation}
Take all coefficients of the difference as generators. If
$A_{p-1}\subset B$, the identity is automatic by expansion along
the last column.
\item \emph{Nodes.} Take $M$ to be a generic $(n-1)\times n$ matrix
in the mixed case and an upper unitriangular $n\times n$ matrix in
the equivariant case. Each free entry $M_{ji}=m_{ij}$ is a node
$(i,j)$, with the column index first.
\item \emph{Rank conditions.} For $1\le r,p<n$ put
$\rho_b(r,p)=\#\{h\le p:b(h)\le r\}$. Add all minors of size
$\rho_b(r,p)+1$ of the northwest $r\times p$ block of $MC(1)$.
Here the rows of $C(1)$ are in their usual order $1,\ldots,n$.
\item \emph{Initial ideal.} Let $I_0\subseteq\mathbb Q[f,m]$ be
generated by steps~3 and~5. Put
\[
 \Delta=\prod_{p=1}^{n-1}\big(P_{A_p}(1)\,[s^{d_p}]P_{T_p}(s)\big).
\]
Introduce a new variable $\tau$ and compute a Gr\"obner basis of
$(I_0,\tau\Delta-1)$. Compare the exponent of $\tau$ first, then
the $f$-monomials, then the $m$-monomials, using graded reverse
lexicographic order within each block. Let $J$ be generated by
the leading monomials that do not involve $\tau$.
\item \emph{Count.} Mark a set $S$ of $k$ nodes. In the monomial
generators of $J$ set each unmarked node variable to $1$. Then
$N_S$ is the number of monomials in $f$ and the marked variables
divisible by none of the resulting generators. A generator $1$
gives zero.
\end{enumerate}
\end{construction}

Only the last step depends on $S$. The counts are finite: unless a
generator becomes $1$, the generators after erasure include a pure
power of each remaining variable. These powers bound the exponents
to test. Theorem~\ref{th:main} holds for any ordering of the variables
within each block, though the individual counts can depend on it.

\begin{example}[The $q_1q_2$ coefficient of the identity]\label{ex:three}
Let $a=b=321$, $t=123$, $d=(1,1)$. Then $k=2$. Each $A_p$ is
maximal and each $T_p$ minimal, so the nonzero polynomials and
the frame are
\[
 P_{\{3\}}=P_{\{2,3\}}=1,\qquad
 P_{\{1\}}=us,\qquad P_{\{1,2\}}=vs,\qquad
 C(s)=\begin{pmatrix}us&0\\0&1\\1&0\end{pmatrix}.
\]
The only frame minor to check is on rows $2,1$, in that order:
\[
 D_{\{1,2\}}=\begin{vmatrix}0&1\\us&0\end{vmatrix}
 =-us,\qquad P_{\{1,2\}}D_{\{3\}}=vs.
\]
Thus $u+v=0$ and $\Delta=uv$. For $b=321$ the first row and column
of the northwest $2\times2$ block of $MC(1)$ must vanish.

\emph{Mixed rule.} Take $u>v$ and order the nodes lexicographically
by $(i,j)$, earlier nodes larger.
\[
 M=\begin{pmatrix}m_{11}&m_{21}&m_{31}\\m_{12}&m_{22}&m_{32}\end{pmatrix},
 \qquad
 MC(1)=\begin{pmatrix}u m_{11}+m_{31}&m_{21}\\u m_{12}+m_{32}&m_{22}\end{pmatrix}.
\]
Hence
\[
 I_0=(u+v,\,u m_{11}+m_{31},\,u m_{12}+m_{32},\,m_{21}).
\]
For example, a new leading monomial comes from cancelling the $u$-terms:
\[
 m_{12}(u m_{11}+m_{31})-m_{11}(u m_{12}+m_{32})
 =m_{12}m_{31}-m_{11}m_{32}.
\]
Step~6 gives
\[
 J=(u,\,v m_{11},\,v m_{12},\,m_{12}m_{31},\,m_{21}).
\]
Write $ij$ for $(i,j)$. To avoid a generator $1$ we must mark
$21$ and one of $12,31$. For instance, $S=\{12,21\}$ gives
$(u,v,m_{12},m_{21})$ after erasure. In either case only $1$ survives. Hence
\[
 c_{321,321}^{123,(1,1)}(y;z)
 =(y_1-z_2)(y_2-z_1)+(y_2-z_1)(y_3-z_1).
\]
\emph{Equivariant rule.} Instead take
\[
 M=\begin{pmatrix}1&m_{21}&m_{31}\\0&1&m_{32}\\0&0&1\end{pmatrix},
 \qquad
 MC(1)=\begin{pmatrix}u+m_{31}&m_{21}\\m_{32}&1\\1&0\end{pmatrix}.
\]
Now $I_0=(u+v,u+m_{31},m_{21},m_{32})$ and
$J=(u,v,m_{21},m_{32})$. We obtain directly
\[
 c_{321,321}^{123,(1,1)}(y;y)=(y_2-y_1)(y_3-y_2).
\]
In contrast, the first mixed term at $z=y$ is $-(y_2-y_1)^2$.
\end{example}

\begin{example}[Multiplicity two]\label{ex:four}
Let $a=b=4321$, $t=3412$, $d=(1,1,1)$, so $k=2$ again.
Order the free coefficients $f_0,\ldots,f_{11}$ first by increasing
$p$, then lexicographically by the positions of $B$ in the word $a$,
then by increasing power of $s$. Keep the node order of
Example~\ref{ex:three}.
The mixed initial ideal has three minimal generators involving
only nodes:
\[
 m_{13}m_{22}m_{31}^2m_{42},\qquad
 m_{13}m_{22}m_{31}m_{41},\qquad m_{32}m_{41}.
\]
For $S=\{31,41\}$, erasure in the \emph{whole} initial ideal gives
$(f_0,\ldots,f_{11},m_{31}^2,m_{41})$. The standard monomials
$1,m_{31}$ give $N_S^{\mathrm{mix}}=2$. Writing
$L_{ij}=y_i-z_j$ and $R_{ij}=y_i-y_j$, the two results are
\begin{align*}
 c_{a,b}^{t,d}(y;z)
 &=(L_{13}+L_{22}+L_{31})(L_{32}+L_{41})+L_{41}(L_{31}+L_{42}),\\
 c_{a,b}^{t,d}(y;y)
 &=R_{32}(R_{21}+R_{31}+R_{42}+R_{43})+R_{41}(R_{21}+R_{43}).
\end{align*}
The square in the initial ideal affects the multiplicity, not the
exponent of the weight.
\end{example}

\section{One moving condition on a stable map}\label{sec:geometry}

We now explain the construction. We retain the matrix weights and
block Gr\"obner degeneration of \cite{splitDoubleRule}. In place of
odd/even splitting, Kirillov and Maeno's quantum Cauchy identity
\cite{kirillov2000quantum} puts the change of parameters at one
marked point, where we need only an \emph{ordinary} degeneracy locus.
The other two marks encode $a$ and $t$. This argument does not
require quantization to be multiplicative.

Work over $\C$. Let $E$ have diagonal weights $-y_i$ and let
$X=\Fl(E)$ be the variety of complete flags of subspaces, with
tautological flag $U_\bullet$. Set $x_i=-c_1(U_i/U_{i-1})$.
Write $B^-,B^+$ for the lower and upper triangular groups. Let
$\Omega_w$ and $X_w$ be the closures of their respective orbits
of the coordinate flag $w$. Then $\Omega_w$ has codimension
$\ell(w)$, $X_w$ has dimension $\ell(w)$, and the equivariant
classes $\sigma_w=[\Omega_w]$ and $[X_w]$ are dual under integration
\cite[Proposition~3.1]{mihalcea2006positivity}. Indeed,
$\Omega_u$ and $X_t$ meet only if $u\le t$ in Bruhat order, and
for $u=t$ meet transversely at one point \cite{brion2005lectures};
for $u<t$ the integral has negative degree. The conditions for
$\Omega_w$ bound the ranks from $U_p$ to the first $r$ coordinates
by $\rho_w(r,p)$. Dually these are the ranks from the coordinate
$r$-space in $E^*$ to the quotient $U_p^*$. This is the quotient-flag
convention of \cite[\S\S 2.3--2.4]{splitAndersonChen}, with
weights $y_i$ on $E^*$, so $\sigma_w=\Sch_w(x;y)$.

\subsection{Changing the parameters of one insertion}
Let $\M_d=\M_{0,3}(X,d)$ with evaluations $\ev_0,\ev_1,\ev_\infty$,
where $d_p$ is the degree against $c_1(\det U_p^*)$. We use the
projective coarse space and its fundamental cycle, as in
\cite[\S\S 2.5--2.6]{splitAndersonChen}. Since $T_X$ is globally
generated, $X$ is convex. The space $\M_d$ has pure dimension
$\dim X+2|d|$, and the boundary of reducible domains has smaller
dimension \cite[Theorems~2 and~3]{splitFultonPandharipande}.
Here $c_1(T_X)=2\sum_{p<n}c_1(\det U_p^*)$ in ordinary cohomology.
On the smooth-domain locus the three marks identify the source
uniquely with $(\PP^1,0,1,\infty)$; this locus is smooth and there
are no stabilizers.

\begin{lemma}\label{lem:insert}
In the mixed case let the additional torus with parameters $z$ act
trivially on $X$. Then
\begin{equation}\label{eq:gw}
 c_{a,b}^{t,d}(y;z)=
 \int_{\M_d}\ev_0^*\sigma_a\,\ev_1^*\Sch_b(x;z)\,\ev_\infty^*[X_t].
\end{equation}
In particular, the polynomial at the middle mark is classical.
\end{lemma}
\begin{proof}
Write $r\cdot u=b$ for $ru=b$ with $\ell(r)+\ell(u)=\ell(b)$.
The classical and quantum Cauchy identities give
\begin{align*}
 \Sch_b(x;z)&=\sum_{r\cdot u=b}\Sch_r(y;z)\,\Sch_u(x;y),\\
 \QSch_b(x;z)&=\sum_{r\cdot u=b}\Sch_r(y;z)\,\QSch_u(x;y).
\end{align*}
The first follows from Macdonald's convolution identity
\cite[(6.7)(vi)]{notes}. The second is Kirillov and Maeno's
formula \cite{kirillov2000quantum},
\href{https://arxiv.org/pdf/q-alg/9610022v3\#page=22}{\S 4.3,
Proposition~11, (14) of the preprint}. Indeed, put $w=b$ and
replace their $(y,z)$ by $(-z,-y)$. Since $ub^{-1}=r^{-1}$,
their classical factor in our convention is
$\Sch_{r^{-1}}(-z;-y)=\Sch_r(y;z)$ by \cite[(6.4)(iii)]{notes}.
Equivalently one can apply the linear quantization map
\cite{fomin1997quantum} in $x$ to the first identity, using
\cite[(10)]{lam2014quantum}.

For $u\in S_n$ the coefficient of $q^d\QSch_t(x;y)$ in the
equal-parameter product with factors $a,u$ is the degree-$d$
equivariant invariant with insertions $\sigma_a,\sigma_u,[X_t]$
\cite[Corollary~8.6]{splitAndersonChen}. Here it is the selected
term, not the whole polynomial product, that must fit in rank $n$.
Every reduced right factor $u$ of $b$ belongs to $S_n$. Multiply
the second identity by $\QSch_a(x;y)$ and use the first inside
the resulting integral.
\end{proof}

\subsection{The incidence cycle}
Let $V$ be the affine space of free entries of $M$, of dimension
$D$. In the mixed case take $M:E\to F$ with $F$ of weights
$-z_1,\ldots,-z_{n-1}$. In the equivariant case identify $V$ with the
strictly upper triangular matrices via $M-1$, with the torus acting
by conjugation. As a representation $V$ has coordinate directions
of weights
\[
 \lambda_{ij}=y_i-z_j\quad\text{or}\quad
 \lambda_{ij}=y_i-y_j\quad(i>j),
\]
respectively. On $\M_d\times V$ let $Z$ be the locus
\begin{equation}\label{eq:incidence}
 \ev_0\in\Omega_a,\qquad \ev_\infty\in X_t,\qquad
 \operatorname{rank}\big(U_p(\ev_1)\xrightarrow{M} F_{\mathrm{top}\ r}\big)
 \le \rho_b(r,p).
\end{equation}
The last arrow includes projection to the first $r$ coordinates;
use $E$ in place of $F$ in the equivariant case. By
\cite[Proposition~4.2]{splitFultonFlags} it suffices here and in
step~5 to use the essential pairs $(r,p)$, those with
$b(p)>r\ge b(p+1)$ and $b^{-1}(r)>p\ge b^{-1}(r+1)$.
Write $\pi:Z\to V$ for the proper projection.

\begin{proposition}\label{prop:projection}
The locus $Z$ has dimension at most $D-k$. Its $(D-k)$-cycle
is generically reduced, supported generically on smooth-domain
maps with endpoints in the open cells of $\Omega_a,X_t$, and
\[
 \pi_*[Z]_{D-k}=c_{a,b}^{t,d}(y;z)
 \quad\text{in the equivariant Chow ring of }V
\]
in the mixed case, with $z=y$ in the equivariant case.
\end{proposition}
\begin{proof}
First impose the two endpoint conditions. Simultaneous translation
of the map by $G=\mathrm{GL}(E)$ gives diagonal infinitesimal
variations of the two evaluations. Since
\[
 \operatorname{diag}(\mathfrak g)+
 (\mathfrak b^-\oplus\mathfrak b^+)=\mathfrak g\oplus\mathfrak g,
\]
the evaluation pair is transverse to every product of a lower and
an upper triangular orbit: map the displayed equality to the two
tangent spaces of $X$ at the evaluations. This works on the
smooth-domain locus and on each smooth $G$-invariant stratum of
the boundary. Such a finite stratification is obtained by taking
the smooth locus of the reduced boundary and iterating on its
complement. Hence the endpoint locus has
dimension at most $\ell(t)-\ell(a)+2|d|$. Only smooth domains and
the open endpoint cells can attain this dimension. There the
intersection is transverse.

For any middle flag choose an adapted invertible frame $P$, locally
in families. In the mixed case $M\mapsto MP$ is a linear isomorphism.
Append a \emph{free} last row to $MP$. The tests do not involve it:
for $p=n$ or $r=n$ the bound is $\min(p,r)$. On the transpose of
this square matrix the tests define the matrix Schubert variety
of $b$ in the convention of
\cite[Definition~1.3.1 and Theorem~A]{knutson2005grobner},
reduced and irreducible of codimension $\ell(b)$.
In the equivariant case allow an extra $L\in B^-$ on the left of
$MP$. The tests are unchanged, and $(L,M)\mapsto LM$ identifies
$B^-\times U^+$ with the open Gauss cell in $G$, where $U^+$ is
upper unitriangular. Thus $(L,M)\mapsto LMP$ is an open immersion
relative to the family of flags, and the tests on its transpose
are again the same matrix Schubert conditions.

In each case, after adjoining the auxiliary factor (a row or $B^-$),
we therefore have an open subset of the product of the base with
the matrix Schubert variety. In particular the fiber in $V$ over
any flag is empty or reduced of pure codimension $\ell(b)$. The
locus where the projection to the flag is not smooth has strictly
smaller fiber dimension over every flag: after adjoining the
auxiliary factor it lies over the singular locus of the matrix
Schubert variety. Adding the fiber bound $D-\ell(b)$ to the
endpoint bound gives $D-k$, with strict inequality on the
excluded strata.

Let $W_b\subset X\times V$ be the moving locus alone. It has the
expected codimension by the same charts (and is nonempty, using
the flag $b$ and the identity or its first $n-1$ rows). For this
class calculation append a \emph{zero} row to the mixed map, with
target line of weight $-z_n$; again the additional tests are vacuous.
Apply \cite[Theorem~8.2(a),(d)]{splitFultonFlags} on the smooth
space $X\times V$ to the dual map. Its source flag has successive
weights $z_r$, its quotient flag $U_p^*$ has successive roots
$x_p$, and the rank bound is $\#\{h\le p:b(h)\le r\}$. Thus
$[W_b]=\Sch_b(x;z)$, or $\sigma_b$ in the triangular case.
We work on finite-dimensional approximations to the torus
classifying space \cite{edidin1998equivariant}, where the same
dimension and smoothness checks apply locally over the base.

Now take the refined pullback of $\Omega_a\times X_t\times W_b$
along $(\ev_0,\ev_\infty,\ev_1,\mathrm{id}_V)$ to $\M_d\times V$.
The graph is a regular embedding since the target is smooth.
The resulting class is supported on $Z$ in dimension $D-k$
\cite[\S\S 6.2, 8.1--8.2]{splitFultonIntersection}. At the generic
point of each component of that dimension the endpoints are
transverse, and the matrix charts give transversality to $W_b$
by varying $M$ alone: there $W_b\to X$ is smooth. Thus every
generic multiplicity is one, and no smaller stratum can contribute.
Projecting this cycle to $V$ gives the integral in
Lemma~\ref{lem:insert} by equivariant homotopy invariance.
\end{proof}

\section{The geometry of the frame minors}\label{sec:frame}

For each $p$, group the polynomials $P_B$ with $|B|=p$ into a
tuple $P_p$ and homogenize them to degree $d_p$. We read their
subscripts as Pl\"ucker coordinates, taking the rows of each minor
in the order given by $a$. The coefficients of $s^0$ and $s^{d_p}$
are the values at $0$ and $\infty$, respectively.
The order of the rows affects only signs, not the vanishing tests
in step~1. In particular, if those tests conflict, a smooth-domain
map cannot have both endpoints in the required open cells.
Proposition~\ref{prop:projection} then gives zero as prescribed.
Henceforth assume there is no conflict.

Put $h_p=P_{A_p}$. By the elimination order of step~6,
\[
 I=(I_0,\tau\Delta-1)\cap\mathbb Q[f,m]=I_0:\Delta^\infty,
 \qquad J=\ini(I).
\]
Indeed, adjoining $\tau$ inverts $\Delta$, and a leading monomial
free of $\tau$ comes from a polynomial free of $\tau$. We first
justify the factors $h_p(1)$ of $\Delta$.

\begin{lemma}\label{lem:chart}
On the smooth-domain open endpoint locus one may require
$h_p(1)\ne0$ for every $p$ without losing any component of $Z$
of dimension $D-k$.
\end{lemma}
\begin{proof}
Represent a map by its Pl\"ucker forms $P_p$, unique up to one
scalar for each $p$. On the open endpoint cells the Pl\"ucker
coordinates $P_{A_p}(0)$ and $P_{T_p}(\infty)$ do not vanish;
normalize the former to one. On the endpoint locus \emph{before}
imposing the moving condition, the connected group $\C^*$ acts
by $s\mapsto cs$, preserving every irreducible component. For
each map, $h_p(c)\ne0$ for all $p$ for general $c$, since
$h_p(0)=1$. The excluded locus therefore has smaller dimension on
each component. The uniform fiber bound $D-\ell(b)$ for the
moving condition in Proposition~\ref{prop:projection} preserves
this strict dimension drop.
\end{proof}

\begin{lemma}\label{lem:forms}
The affine scheme defined by $I$ has dimension at most $D-k$.
Its components of dimension $D-k$ agree on dense open sets over
$V$ with the corresponding components of $Z$.
\end{lemma}
\begin{proof}
First work on $\Delta\ne0$. A degree-$d$ map to the product
of the Pl\"ucker projective spaces is exactly a tuple of forms
of the indicated degrees without a common zero within any one
$P_p$, up to the scalars already normalized. This description
works in families: on $\PP^1$ over the base the pullback of
$\mathcal O(1)$ from factor $p$ is $\mathcal O(d_p)$ tensored
with a line bundle from the base, and the nonvanishing pivot at
$0$ trivializes the latter.

The submatrix of the first $p$ columns on rows $a(1),\ldots,a(p)$
is lower triangular, so $D_{A_p}=h_1\cdots h_p$. After inverting
$\prod_{p<n}h_p$, the frame equations \eqref{eq:frame} read
\[
 \frac{D_B}{D_{A_p}}=\frac{P_B}{h_p}.
\]
Thus the first $p$ columns of $C(s)$ span a direct summand with
Pl\"ucker coordinates $P_B$, and these summands are nested.
Conversely, for a flag in this chart, Cramer's rule gives column
$p$ of $C(s)$ divided by $h_p$ as the unique vector of its $p$-plane
with entries $(0,\ldots,0,1)$ on rows $a(1),\ldots,a(p)$. Indeed,
replacing the last of these rows by any $i\notin A_{p-1}$ gives
the row order of step~3, so the numerator is $P_{A_{p-1}\cup\{i\}}$
without a sign. The columns therefore form an adapted frame,
giving the displayed ratios.

The argument works over any coefficient algebra: the product of
the $h_p(s)$ has constant coefficient one, hence is a non-zero-divisor
in the polynomial ring in $s$. Thus the polynomial flag relations
in one direction and the frame identities in the other hold
even before inverting this product, and at infinity by homogenization.
This proves scheme-theoretic equivalence on the basepoint-free locus.

At $0$ column $p$ of $C(0)$ vanishes in rows $i<a(p)$
by the single-pivot replacements forbidden in step~1. Conversely
these zeros force all forbidden minors to vanish by determinant
expansion. This gives the lower triangular cell; reversing the
inequalities with pivots $t(p)$ gives the upper triangular cell
at $\infty$. The pivots there are nonzero by the factors
$[s^{d_p}]P_{T_p}$ of $\Delta$. At $1$ the other factors $h_p(1)$
make $C(1)$ an adapted frame through dimension $n-1$, so step~5
imposes exactly the third condition of \eqref{eq:incidence}.

It remains to bound the dimension of the complement of this
open set, for which geometric points suffice. At such a
point factor $P_p=g_p\widehat P_p$, where $g_p$ is the common
factor of its coordinates, normalized by $g_p(0)=1$, of degree
$e_p$. It is nonzero at $1$ and $\infty$ by the chart conditions.
Since column $p$ has factor $g_p$, both sides of \eqref{eq:frame}
have the same factor $g_1\cdots g_p$, which cancels.
Removing the $g_p$ also merely rescales the
columns at $1$. We obtain a genuine map with the same incidence
conditions in degree $d-e$. Thus the stratum for fixed $e$ is
covered by the image of the multiplication morphism from the
lower-degree map chart times the choices of the $g_p$, costing
at most $|e|$ parameters. By Proposition~\ref{prop:projection}
in this lower degree the stratum has dimension at most
\[
 \big(D-k-2|e|\big)+|e|=D-k-|e|.
\]
There are only finitely many $e$. Thus no common factor of
positive degree contributes at the top. Saturation takes the
scheme-theoretic closure from $\Delta\ne0$: it leaves this open
scheme unchanged and no component is contained in $\Delta=0$.
Lemma~\ref{lem:chart} now identifies dense opens of the
dimension-$D-k$ components, over the same node space $V$.
\end{proof}

\section{The standard-monomial count}\label{sec:count}
\begin{proof}[Proof of Theorem~\ref{th:main}]
For $k<0$ use homogeneity. Section~\ref{sec:frame} settles any
conflict in step~1. In the remaining cases we apply the projection
argument of \cite{splitDoubleRule} to the present affine chart.
Extending scalars to $\C$ does not change leading
monomials. Set $A=\C[m]$, $R=A[f]/I$. Grade variables by the
weights of their coordinate directions. Normalization assigns
each free coefficient of $P_B$ for $|B|=p$ the weight
$\sum_{h\le p}y_{a(h)}-\sum_{i\in B}y_i$. In particular
the $(i,p)$ entry of $C(s)$ has weight $y_{a(p)}-y_i$ when nonzero.
Thus the frame equations, the minors of step~5 and $\Delta$ are homogeneous
for the torus grading, as is the saturation.

The scheme-theoretic image of $\operatorname{Spec}R$ in $V$ has ideal
$I\cap A$ and dimension at most $D-k$. At a generic point
$\mathfrak p$ of this image of codimension $k$ in $V$, the
multiplicity of the proper pushforward in
Proposition~\ref{prop:projection} is
$\operatorname{length}_{A_{\mathfrak p}}R_{\mathfrak p}$ by
Lemma~\ref{lem:forms}. Indeed $(A/(I\cap A))_{\mathfrak p}$
is Artinian and the generic fiber there is zero-dimensional by the
dimension bound on $R$. It is of finite type over the residue field,
hence finite. Filtering $R_{\mathfrak p}$ by powers of the nilpotent
maximal ideal of the Artinian base now gives finite length.
Each local factor contributes its length times its residue field
degree, exactly the proper pushforward multiplicity since the
dense open identifications preserve the function fields.
Components with smaller image push forward to zero. The affine
chart itself need not project properly.

Filter $R$ as an $A$-module by spans of increasing initial segments
of the $f$-monomials. Each monomial has finitely many predecessors
in the chosen graded order and the filtration exhausts $R$.
The successive quotient at $f^\alpha$ is $A/J_\alpha$,
where $J_\alpha$ is the ideal of coefficients of $f^\alpha$ in
relations in $I$ having no larger $f$-monomial. Each $J_\alpha$
is torus homogeneous and contains $I\cap A$. The grading shift
by the weight of $f^\alpha$ does not change the cycle. Every
height-$k$ prime containing any $J_\alpha$ is one of the finitely
many generic points above. At each of them the localized filtration
stabilizes by finite length. Thus only finitely many $J_\alpha$
have codimension $k$, and by additivity of lengths the projected
cycle is the sum of the codimension-$k$ cycles of $A/J_\alpha$.

We degenerate these quotients in the \emph{node ring} $A$. Its
grading is positive: the functional $y_i\mapsto1,\ z_j\mapsto0$
in the mixed case, or $y_i\mapsto i$ in the triangular case, is
strictly positive on every node weight. No such assumption on
the $f$-weights is needed. Flat Gr\"obner degeneration preserves
dimension and the equivariant class of each codimension-$k$ cycle
\cite[Theorem~1.7.1]{knutson2005grobner}. By the block order,
\[
 m^\beta\in\ini(J_\alpha)
 \quad\Longleftrightarrow\quad f^\alpha m^\beta\in J.
\]
Indeed every multiple of a leading monomial is itself the leading
monomial of a relation. For a monomial ideal of codimension at least $k$, each
codimension-$k$ component is a coordinate space $m_S=0$ with
$|S|=k$. Its class is $\prod_{ij\in S}\lambda_{ij}$. Its generic
length is computed over the field of rational functions in the
unmarked nodes, equivalently by erasing them in the monomial
generators. The resulting quotient in the $k$ marked variables
is zero or supported at the origin, since a smaller coordinate
prime would have height less than $k$. It is zero if the original
ideal has codimension greater than $k$.

For fixed $\alpha$, a marked monomial survives this erasure for
$\ini(J_\alpha)$ precisely when its product with $f^\alpha$
survives erasure for $J$: on either side membership after erasure
means membership before erasure after multiplication by some
monomial in the unmarked nodes. Thus the finite sum of the
generic lengths over $\alpha$ is exactly $N_S$. Substitution
of the two lists of weights proves both formulas.
\end{proof}

\subsection{A vanishing test and partial flags}
The construction admits a direct explanation of the degree
test of \cite[Theorem~5.3(1)]{samuelquantum}. Write
$\epsilon_i(w)=[w(i)>w(i+1)]$ and set $d_0=d_n=0$.

\begin{proposition}
Both sums vanish if, for some $1\le i<n$,
\[
 2d_i-d_{i-1}-d_{i+1}+\epsilon_i(t)>
 \epsilon_i(a)+\epsilon_i(b).
\]
\end{proposition}
\begin{proof}
Fix a smooth-domain map in $Z$ and fix its matrix and all
subbundles $U_j$ except $U_i$. The missing line
$U_i/U_{i-1}$ is the image of a subbundle injection
\[
 L=\mathcal O_{\PP^1}(d_{i-1}-d_i)\longrightarrow
 H=U_{i+1}/U_{i-1}
\]
up to scalar. The injections with locally free quotient are
open in $\PP H^0(L^*\otimes H)$, of dimension at least
$1+2d_i-d_{i-1}-d_{i+1}$ by Riemann--Roch. At each mark,
requiring the original line costs at most one linear equation.
We need do this only at descents of $a,b$ and ascents of $t$,
respectively: the essential tests omit the $i$-plane at an
ascent, and reversing the rows sends $X_t$ to $\Omega_{w_0t}$,
where $w_0$ is the longest permutation. Thus the dimension left
is at least
\[
 2d_i-d_{i-1}-d_{i+1}+\epsilon_i(t)-\epsilon_i(a)-\epsilon_i(b)>0.
\]
The original injection belongs to this open subset of a projective
linear space. Distinct points give distinct maps with the three
marks fixed. At a general point of any top component this gives
a positive-dimensional fiber in that component, proving vanishing.
\end{proof}

\begin{corollary}
The two rules also give positive formulas for the mixed and
equivariant quantum coefficients of partial flags of type~A.
\end{corollary}
\begin{proof}
For a parabolic subgroup $W_P$ generated by the $s_i$ with
$i\in P$, take $a,b,t$ minimal in their right cosets and let
$d$ be the Peterson--Woodward lift of the partial degree. It
agrees with that degree outside $P$ and is characterized by
$\sum_{i\in H}r_i\in\{0,-1\}$ for every interval $H\subseteq P$,
where $r_i=2d_i-d_{i-1}-d_{i+1}$. The lift is effective: on each
maximal interval $[l,h]\subset P$ the successive differences
$d_i-d_{i-1}$ for $l\le i\le h+1$ are nondecreasing integers
differing by at most one. They cannot have both signs, so the
intermediate degrees lie between the nonnegative endpoint degrees.
Put $P'=\{i\in P:r_i=0\}$ and write $w_P,w_{P'}$ for the longest
elements of the respective subgroups.

By the mixed comparison \cite[Proposition~2.9]{samuelquantum}
the desired coefficient equals the full-flag coefficient with
data $(a,b,t w_P w_{P'},d)$. Indeed every reduced right factor
of $b$ is still minimal in its coset, since any right descent of
that factor is a right descent of $b$. Thus parabolic quantization
\cite[Lemma~18]{lam2014quantum} gives the same change of parameters
as in Lemma~\ref{lem:insert}, and the equivariant comparison
\cite[Proposition~2.10]{huang2015equivariant} applies term by term.
Apply Theorem~\ref{th:main}.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
At the author's request, an AI assistant using the Copilot SDK in
VS Code developed the quantum extension of the node rule, drafted
the argument and wrote the verification code. The classical rule
and the triple quantum results used here are cited separately.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}